\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textnormal{doi:#1}}}

\newcommand{\RR}{\mathbb R}

\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Id}{\operatorname{Id}}
\newcommand{\one}{\mathbf 1}
\title[Gaussian action Hamiltonians]{Poisson local statistics for almost every Hamiltonian in a Gaussian action ensemble}
\hypersetup{pdftitle={Poisson local statistics for almost every Hamiltonian in a Gaussian action ensemble},pdfauthor={Y. T. Miah}}
\author{Y. T. Miah}
\date{26 December 2026}
\subjclass[2020]{Primary 81Q50; Secondary 60G15, 11P21, 60F15}
\keywords{Spectral gaps, Gaussian field, action Hamiltonian, occupation density, point process}
\begin{document}
\begin{abstract}
For almost every Hamiltonian in a Gaussian ensemble of strictly convex
action Hamiltonians, the unfolded levels in the energy band
$[1/64,1/32]$, viewed from a uniform unfolded origin, converge locally
to the unit Poisson process. In dimension $d\ge4$ we perturb a
quadratic Hamiltonian by a stationary Gaussian field with spectral
density proportional to $(1+|\xi|^2)^{-r-d/2}$, where $2<r<d-1$,
conditioning on a positive-probability bound on its $C^2$ norm.
A single realization $H$ determines both the exact levels $H(m/N)$,
with $m\in\{0,\ldots,N\}^d$, and the classical volume used to unfold
them. The limit holds along all positive integers $N$, with no random
dilation of the grid.
From a uniformly chosen level, any fixed number of successive gaps
converge jointly to independent mean-one exponentials. The factorial
correlations are also Poisson in the limit at every fixed order.
These laws provide an instance of the Berry--Tabor prediction for this
ensemble.
\end{abstract}
\maketitle
\section{The model and the gap theorem}

An exponential gap law for a freshly sampled Hamiltonian at each lattice scale does not describe the spectrum of one Hamiltonian. Here the realization is drawn only once. It determines both the eigenvalues on every action grid and the volume used to put them on a common spacing scale. We prove a gap law for almost every such realization, not merely a limit after averaging over the Hamiltonian. The stochastic input is a covariance lower bound at frequencies up to the reciprocal grid spacing. It leaves enough independent variation to separate levels at the much finer scale of their mean spacing.

\subsection{A fixed law and an exact spectrum}
Fix an integer $d\ge4$ and a real number
\begin{equation}\label{eq:range}
 2<r<d-1.
\end{equation}
Let $F$ be a real centred stationary Gaussian field on $\RR^d$ with covariance
\begin{equation}\label{eq:covariance}
 \begin{aligned}
 K(z)&=\int_{\RR^d}e^{i\xi\cdot z}f(\xi)\,d\xi,\\
 f(\xi)&=c_{d,r}(1+|\xi|^2)^{-r-d/2},
 \qquad c_{d,r}=\frac{\Gamma(r+d/2)}{\pi^{d/2}\Gamma(r)}.
 \end{aligned}
\end{equation}
There is no further Fourier prefactor in this convention. Polar integration gives $\int f=1$, so $K(0)=1$. We use the $C^2$ modification established in Lemma~\ref{lem:regularity}.

Put
\[
 D=[0,1]^d,\qquad I_c=(1/2,\ldots,1/2),\qquad q(I)=|I-I_c|^2,
\]
and define
\[
 \|F\|_{C^2(D)}=\max_{|\alpha|\le2}\sup_{I\in D}|\partial^\alpha F(I)|.
\]
Choose a fixed integer $B_0\ge1$ such that the event
\begin{equation}\label{eq:good-event}
 \mathcal G=\{\|F\|_{C^2(D)}<B_0\}
\end{equation}
has positive probability. Such an integer exists by almost-sure $C^2$ regularity. Throughout the paper,
\begin{equation}\label{eq:hamiltonian}
 \varepsilon=(4096dB_0)^{-1},\qquad H=q+\varepsilon F.
\end{equation}
The probability law in the main theorem is precisely the law in \eqref{eq:covariance}, conditioned on $\mathcal G$. The function $F$, and hence $H$, is sampled once.

For each integer $N\ge1$, let $h=N^{-1}$ and
\[
 \mathcal H_N=(\mathbb C^{N+1})^{\otimes d}.
\]
In the joint basis indexed by $m\in\{0,\ldots,N\}^d$, define commuting action operators and their functional calculus by
\begin{equation}\label{eq:exact-quantization}
 A_{j,N}e_m=\frac{m_j}{N}e_m,
 \qquad
 \widehat H_N=H(A_{1,N},\ldots,A_{d,N}).
\end{equation}
Thus the spectrum, with all its levels, is exactly
\begin{equation}\label{eq:exact-energies}
 E_{N,m}=H(m/N),\qquad m\in\{0,\ldots,N\}^d.
\end{equation}
No approximation to another operator is used in this definition.

Fix the energy band
\begin{equation}\label{eq:band}
 [a_0,b_0]=[1/64,1/32].
\end{equation}
On the event $\mathcal G$, write
\begin{equation}\label{eq:classical-volume}
 V_H(E)=\vol\{I\in D:H(I)\le E\},\qquad \rho_H(E)=V_H'(E).
\end{equation}
The density exists, is positive and is $C^1$ on the band, as shown in Lemma~\ref{lem:band}. List the spectral levels there increasingly as $E_{N,1},\ldots,E_{N,M_N}$, and set
\begin{equation}\label{eq:unfolding}
 x_{N,j}=N^d\bigl(V_H(E_{N,j})-V_H(a_0)\bigr).
\end{equation}

\begin{theorem}\label{thm:main}
Under the law \eqref{eq:covariance} conditioned on \eqref{eq:good-event}, almost surely the following statements hold simultaneously.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $N$, the full spectrum \eqref{eq:exact-energies} is simple, and neither endpoint of \eqref{eq:band} is a spectral level.
\item With $\Theta_H=V_H(b_0)-V_H(a_0)>0$,
\[
 M_N=N^d\Theta_H+O_H(N^{d-1}).
\]
\item For every $s\ge0$,
\begin{equation}\label{eq:gap-law}
 \lim_{N\to\infty}\frac{1}{M_N-1}
 \#\{1\le j<M_N:x_{N,j+1}-x_{N,j}\le s\}=1-e^{-s}.
\end{equation}
\end{enumerate}
The limit is along all positive integers $N$, using the same fixed Hamiltonian and its own unfolding \eqref{eq:unfolding}.
\end{theorem}

Theorem~\ref{thm:local} strengthens the gap law to convergence of the entire local configuration around an unfolded-volume origin and of the configuration around a uniformly chosen level. The latter gives the joint law of any fixed number of successive gaps. Corollary~\ref{cor:gap-moment} adds convergence of gap-length moments for a range of real orders strictly greater than one. Theorem~\ref{thm:pairs} gives the ordered factorial correlation of each fixed order by a separate joint-density and overlap estimate.

For example, $d=4$ and $r=5/2$ satisfy \eqref{eq:range}. The field then has spectral density proportional to $(1+|\xi|^2)^{-9/2}$ and a $C^{2,\gamma}$ modification for every $\gamma<1/2$. The proof makes no assertion of analytic or $C^\infty$ regularity.

The classical realization of \eqref{eq:exact-quantization} is the product of $d$ two-spheres, each with symplectic area $2\pi$. Its moment coordinates range over $D$. On the regular action-angle locus,
\[
 \dot I=0,\qquad \dot\theta=\nabla H(I).
\]
The commuting actions are independent there. On $\mathcal G$, each entry of the perturbation Hessian has absolute value at most $\varepsilon B_0$, so the row-sum estimate gives
\begin{equation}\label{eq:hessian}
 D^2H\succeq(2-d\varepsilon B_0)\Id
 =(2-1/4096)\Id\succeq\Id.
\end{equation}
Thus the classical Hamiltonian is $C^2$ and strictly convex in its actions.

Equivalently, $A_{j,N}=1/2+J_{z,j}/N$ in the spin-$N/2$ representation. The diagonal weights of a product spin coherent state are products of binomial probabilities. If the independent variables $B_j$ have distributions $\operatorname{Binomial}(N,I_j)$, its expectation of $\widehat H_N$ is
\[
 \EE H(B_1/N,\ldots,B_d/N)=H(I)+O_H(N^{-1}).
\]
Taylor's theorem proves this from the zero means of $B_j/N-I_j$ and variances $I_j(1-I_j)/N$. This identifies the classical symbol. The spacing argument itself always uses the exact levels \eqref{eq:exact-energies}.

\subsection{Relation to earlier spacing results}
Berry and Tabor's prediction concerns local spectral statistics of generic integrable systems and distinguishes exceptional systems such as harmonic oscillators \cite{BerryTabor}. A mathematical version must specify the family, its measure, its quantization and the unfolding. Theorem~\ref{thm:main} does so for one Gaussian action ensemble.

To compare fixed-sample statements one must say what remains random after the sample is fixed. Sinai \cite{Sinai} and Major \cite{Major} count lattice points in a thin planar strip with random radial profile $f$. Once $f$ is fixed, its dilation is still chosen uniformly in an interval $[a_1 L,a_2 L]$. The corresponding count can be Poisson for almost every profile; Major's Property~A and Remark~2 also explain why a bounded second derivative is an obstruction to those particular multipoint-density hypotheses.

Minami's preprint \cite[Theorems~1--3]{MinamiCMP} separates three statements in the same planar model. Conditions~I and~II give a Poisson mixture under the shape law for a deterministic radius tending to infinity, and a Poisson law under random dilation for almost every shape along a subsequence of scales $L$. Condition~III, a further derivative bound on the joint densities, gives the latter conclusion as $L\to\infty$ without restricting to a subsequence. Thus neither the almost-every-shape quantifier nor a full-scale limit alone distinguishes our result. Here each grid is deterministic, the energy origin varies in a band of one $C^2$ Hamiltonian in dimension $d\ge4$, and the local limit describes both uniform origins and the empirical sequence of neighbouring energy gaps. See also \cite[Proposition~6]{MinamiRIMS} for the planar setting.

For localized random operators, Klopp
\cite[Theorem~1.1 and (1.6)--(1.7) of the preprint]{KloppErgodic}
also obtains a unit Poisson process from a uniform unfolded origin
for almost every fixed realization. The unfolding there uses the
integrated density of states of the random operator, and the proof
uses independence at a distance, Wegner and Minami estimates, and
localization. Here the energies are exact samples of one correlated
field on the action grids; even the unfolding $V_H$ depends on that
realization. Thus the fixed-realization, uniform-origin formulation
itself is not new.

There is another useful distinction between the present quantization and quantum maps. Zelditch \cite{ZelditchMaps,ZelditchAddendum} studies eigenphases on the circle for two-parameter families of integrable maps of the sphere. His almost-everywhere results concern pair correlations, along selected levels or in an average over the quantization parameter. Our local law concerns actual energies in an interval, including consecutive gaps and ordered factorial correlations of each fixed order. The probability law on Hamiltonians and the all-integer limit are also different.

The passage from empty intervals to gaps is also classical. Minami \cite[Proposition~3]{MinamiRIMS} obtains the gap distribution by differentiating the limiting void probability. Marklof \cite[Theorem~2.2]{MarklofVoid} gives a finite-array formulation on the circle. We include the interval version needed here, with its endpoint term and a convex-secant argument, in Lemma~\ref{lem:stop-loss}.

Lachman and Regavim \cite[Theorems~1.2, 1.5 and Corollary~1.7]{LachmanRegavim} obtain Poissonian correlations and spacings by independently adding suitably scaled uniform perturbations to a low-discrepancy sequence modulo one. This is an antecedent for the smoothing mechanism, not a result for grids sampled from a single smooth correlated field. Our independent Gaussian increments are obtained conditionally at a given grid scale, not by imposing independent perturbations on the spectrum across grids.

For rectangular boxes, Kim, Marklof and Welsh \cite[Theorem~1.1]{KMW} prove Poisson pair correlation under quantitative Diophantine assumptions on all squared side ratios. That is a different parameter family and a different statistic.
The distinction is strict: Aistleitner, Blomer and Radziwi\l\l{}
\cite[Theorem~4 and \S7.2]{ABR} construct unit-mean-spacing
sequences with Poisson pair correlation but bounded consecutive gaps. Theorem~\ref{thm:main} establishes neighbouring gaps for the specified Gaussian ensemble; it does not establish a gap theorem for almost every three-dimensional box.

\subsection{The main estimate and the proof structure}
The covariance of the unconditioned sampled energies is
\[
 \Cov(E_{N,m},E_{N,n})=\varepsilon^2K((m-n)/N).
\]
In particular, neighbouring field values are strongly correlated. Nevertheless the sampled covariance dominates a positive multiple of $h^{2r}\Id$. An auxiliary construction on the same probability space splits each sampled vector as a residual vector plus independent innovations of standard deviation $b_h=\beta h^r$.

Let $\mu_h$ be the resulting conditional intensity, with a fixed spatial cutoff, and let $\rho_\chi$ be the corresponding occupation density of the original field. The central estimate is
\begin{equation}\label{eq:key-estimate}
 \EE\|\mu_h-\rho_\chi\|_{L^2(\RR)}^2
 \le C\bigl(h^2+h^{2r}+h^{d-r}\bigr).
\end{equation}
All three powers are greater than one. Summing over $h=1/N$ gives almost-sure convergence along the full sequence without independence between scales. A bounded-differences estimate then controls the actual energy-averaged void integral. After removing the cutoff and unfolding pathwise, that integral tends to $e^{-s}$. The final deterministic lemma converts this limit into \eqref{eq:gap-law}.

All Gaussian identities below are proved under the original, unconditioned law. Conditioning on $\mathcal G$ takes place only after the probability-one conclusion has been expressed in terms of the original field.

\section{Regularity, the classical density and the counting function}

\begin{lemma}\label{lem:regularity}
The field in \eqref{eq:covariance} has a $C^2$ modification on compact subsets of $\RR^d$. Its second derivatives are locally H\"older continuous of every exponent less than $\min(r-2,1)$.
\end{lemma}
\begin{proof}
The change of variables $u=|\xi|^2$ in the radial integral yields
\[
 \int_{\RR^d}(1+|\xi|^2)^{-r-d/2}\,d\xi
 =\frac{\pi^{d/2}\Gamma(r)}{\Gamma(r+d/2)}.
\]
More generally, $\int |\xi|^{2k}f(\xi)\,d\xi<\infty$ for $k<r$. Thus all mean-square derivatives through order two exist. For $|\alpha|=2$ and $0<\gamma<\min(r-2,1)$,
\begin{equation}\label{eq:increment}
 \EE|\partial^\alpha F(x)-\partial^\alpha F(y)|^2
 \le C_\gamma |x-y|^{2\gamma},
\end{equation}
by $|e^{it}-1|\le C_\gamma|t|^\gamma$ and the finite spectral moment of order $4+2\gamma$. The same argument applies to lower derivatives. For a centred Gaussian increment its $p$th absolute moment is a constant depending on $p$ times the $p/2$ power of its variance. Choose $p$ with $p\gamma>d$ and apply the continuity criterion on compact cubes. Increasing $p$ yields H\"older continuity of every exponent below $\gamma$; taking a countable collection of $\gamma$ gives the asserted exponents.

It remains to identify the continuous versions as derivatives of one field. The mean-square fundamental theorem of calculus along coordinate segments follows from the spectral representation and the finite derivative moments. For rational endpoints these identities hold almost surely simultaneously. Riemann sums identify their integrals with integrals of the continuous derivative versions. Continuity then extends the identities to arbitrary endpoints. Applying this first to derivatives of order one and then to order two gives a $C^2$ version of $F$. A countable exhaustion by compact cubes completes the construction. In particular, $\|F\|_{C^2(D)}$ is finite almost surely, which justifies the choice of $B_0$.
\end{proof}

\begin{lemma}\label{lem:band}
On the event $\mathcal G$, the levels in $[a_0,b_0]$ are nonempty compact hypersurfaces in the ball $|I-I_c|<1/4$. On them $|\nabla H|>1/8$. The function $\rho_H$ in \eqref{eq:classical-volume} is positive and $C^1$ on a neighbourhood of this band.
\end{lemma}
\begin{proof}
Put $\eta=\varepsilon B_0\le(4096d)^{-1}$. If $H(I)=E\in[a_0,b_0]$, then
\begin{equation}\label{eq:level-radius}
 a_0-\eta\le |I-I_c|^2\le b_0+\eta<1/16,
 \qquad
 |\nabla H(I)|\ge2\sqrt{a_0-\eta}-\sqrt d\,\eta>1/8.
\end{equation}
At the centre $H(I_c)\le\eta<a_0$, whereas on the sphere of radius $1/4$ one has $H\ge1/16-\eta>b_0$. Every radial segment therefore crosses each intermediate level. Strict convexity \eqref{eq:hessian} makes that crossing unique. The same strict inequalities hold in a slightly enlarged band.

Here is a direct density calculation requiring only the established $C^2$ regularity. For $\theta\in S^{d-1}$, let $u(E,\theta)>0$ be the unique radius for which
\[
 H(I_c+u(E,\theta)\theta)=E.
\]
On the band enlarged by $u_0>0$ at each end the radial derivative
is at least $2\sqrt{a_0-u_0-\eta}-\sqrt d\,\eta>1/8$ for
$u_0$ sufficiently small. The implicit-function theorem therefore gives the required continuous derivatives of $u$. Polar coordinates yield
\begin{equation}\label{eq:radial-density}
 V_H(E)=\frac1d\int_{S^{d-1}}u(E,\theta)^d\,d\theta,
 \qquad
 \rho_H(E)=\int_{S^{d-1}}
 \frac{u(E,\theta)^{d-1}}
 {\partial_uH(I_c+u(E,\theta)\theta)}\,d\theta.
\end{equation}
The integrand is positive and has a continuous derivative in $E$. Compactness of the sphere permits differentiation under the integral. Thus $\rho_H$ is positive and $C^1$, with a positive minimum and a finite maximum on the closed band. The same conclusion agrees with the coarea identity
\[
 \rho_H(E)=\int_{H^{-1}(E)}\frac{d\sigma(I)}{|\nabla H(I)|}.
\]
\end{proof}

Choose a fixed smooth function $\chi$ with $0\le\chi\le1$, equal to one on the ball of radius $1/4$ about $I_c$, and supported in the ball of radius $3/8$. Regard it as a compactly supported function on $\RR^d$. The weighted occupation measure is
\begin{equation}\label{eq:occupation-measure}
 \int_D\chi(I)\,\delta_{H(I)}\,dI.
\end{equation}
We will prove its unconditional $L^2$ density in the next section and denote that density by $\rho_\chi$. On $\mathcal G$, it agrees with $\rho_H$ throughout the band.

\begin{lemma}\label{lem:weyl}
On the event $\mathcal G$, uniformly for $E\in[a_0,b_0]$,
\begin{equation}\label{eq:weyl}
 \#\{m\in\{0,\ldots,N\}^d:H(m/N)\le E\}
 =N^dV_H(E)+O_H(N^{d-1}).
\end{equation}
Almost surely under the conditioned law, all sampled spectra are simple and avoid both band endpoints.
\end{lemma}
\begin{proof}
Partition space into cubes of side $h$ centred on the grid points. The relevant sublevel sets stay a fixed positive distance from the action boundary. Since $H$ is Lipschitz, every cube whose centre and points disagree about sublevel membership lies in an energy collar of width $O_H(h)$ around the level surface. By Lemma~\ref{lem:band}, that collar has volume $O_H(h)$ uniformly in $E$. Comparing the union of the included cubes with the sublevel set and multiplying by $h^{-d}$ proves \eqref{eq:weyl}. For small $h$ no cube meeting these sublevels reaches the boundary of $D$. Finitely many remaining values of $N$ are absorbed in the constant.

For distinct points $x,y$, the difference $F(x)-F(y)$ is a Gaussian variable with variance
\[
 2\int_{\RR^d}(1-\cos(\xi\cdot(x-y)))f(\xi)\,d\xi>0,
\]
since $f$ is positive everywhere. Hence $H(x)=H(y)$ has probability zero. Each individual sampled value also has nonzero variance and therefore avoids a prescribed endpoint almost surely. There are only countably many levels, pairs and integers $N$. Taking their union of null events proves the assertion under the original law; conditioning on the positive-probability event $\mathcal G$ preserves it.
\end{proof}

The symplectic volume element on the regular locus is $(2\pi)^d\,dI$, and division by $(2\pi h)^d$ produces the factor $h^{-d}$ in \eqref{eq:weyl}. This counting estimate will normalize the number of gaps. It gives no individual spectral approximation at their microscopic scale.

\section{An occupation-density estimate on the grid}

In this section and the next two, expectations refer to the unconditioned Gaussian field, enlarged by auxiliary variables when necessary. Write
\[
 \begin{aligned}
 X(I)&=q(I)+\varepsilon F(I),\qquad \mu(x,y)=q(x)-q(y),\\
 v(z)&=\EE|\varepsilon F(I+z)-\varepsilon F(I)|^2.
 \end{aligned}
\]
On a fixed bounded neighbourhood of the support of $\chi$,
\begin{equation}\label{eq:increment-variance}
 c|z|^2\le v(z)\le C|z|^2,
 \qquad |Dv(z)|\le C|z|,
 \qquad |D^2v(z)|\le C.
\end{equation}
Indeed, the gradient covariance is positive definite because the spectral density is positive on $\RR^d$. A Taylor expansion of the covariance gives the lower bound near zero. Away from zero, the strictly positive difference variance and compactness give the lower bound. The upper and derivative bounds follow by differentiating the spectral integral, using its finite second moment.

For $x\ne y$ and $t\ge0$, put
\begin{equation}\label{eq:kernel}
 G_t(x,y)=\frac{1}{\sqrt{2\pi(v(x-y)+t^2)}}
 \exp\left(-\frac{\mu(x,y)^2}{2(v(x-y)+t^2)}\right).
\end{equation}
Let $\varphi_b$ be the one-dimensional centred Gaussian density of standard deviation $b$.

\begin{lemma}\label{lem:kernel}
For total derivative orders $j=0,1,2$ in $(x,y)$ and $0\le t\le\sqrt2$,
\begin{equation}\label{eq:kernel-derivatives}
 |D^jG_t(x,y)|\le C(|x-y|+t)^{-1-j}.
\end{equation}
Moreover,
\begin{equation}\label{eq:kernel-bandwidth}
 |G_t(x,y)-G_0(x,y)|
 \le C\min\{|x-y|^{-1},t^2|x-y|^{-3}\}.
\end{equation}
\end{lemma}
\begin{proof}
Set $w=|x-y|+t$, $S=v(x-y)+t^2$ and $z=\mu(x,y)/\sqrt S$. By \eqref{eq:increment-variance},
\[
 S\asymp w^2,\qquad |DS|=O(w),\qquad |D^2S|=O(1).
\]
Consequently $D^jS^{-1/2}=O(w^{-1-j})$ for $j\le2$. The numerator $\mu$ is $O(|x-y|)$, and its first two derivatives are bounded. It follows that $z$ is bounded, $Dz=O(w^{-1})$ and $D^2z=O(w^{-2})$. Terms with a second derivative of $\mu$ obey the weaker bound $O(w^{-1})$, which is absorbed by $O(w^{-2})$ on the bounded domain. Differentiating $S^{-1/2}e^{-z^2/2}$ proves \eqref{eq:kernel-derivatives}.

Differentiation with respect to $t^2$ gives
\[
 \frac{\partial G_t}{\partial(t^2)}
 =G_t\frac{z^2-1}{2S}=O(|x-y|^{-3}).
\]
Integration from $0$ to $t^2$ gives the second bound in \eqref{eq:kernel-bandwidth}. The first follows by adding the $j=0$ bounds for $G_t$ and $G_0$. The constants can be chosen uniformly for the displayed bounded range of $t$.
\end{proof}

Define
\[
 C_t=\iint\chi(x)\chi(y)G_t(x,y)\,dx\,dy.
\]
Since $d>3$, the singularities $|x-y|^{-1}$ and $|x-y|^{-3}$ are locally integrable. Thus
\begin{equation}\label{eq:continuum-convolution}
 C_0<\infty,\qquad |C_t-C_0|\le Ct^2.
\end{equation}

There are two limiting operations here. Smoothing in energy produces a density for the continuous occupation measure. Replacing the action integral by a lattice sum produces a separate error. In particular, two copies of the same grid point contribute a term of order $h^d/b$ to the second moment, even though the diagonal has zero volume in a continuum integral. This term, not the smooth quadrature error, dictates the upper bound on $r$.

\begin{lemma}\label{lem:occupation}
The measure \eqref{eq:occupation-measure} has an $L^2(\RR)$ density $\rho_\chi$ almost surely. For $0<b\le h\le1$, define
\begin{equation}\label{eq:sampled-density}
 \widehat\rho_{h,b}(E)
 =h^d\sum_{m\in\mathbb Z^d}\chi(hm)\varphi_b(E-X(hm)).
\end{equation}
Then
\begin{equation}\label{eq:occupation-estimate}
 \EE\|\widehat\rho_{h,b}-\rho_\chi\|_2^2
 \le C\left(h^2+b^2+\frac{h^d}{b}\right).
\end{equation}
\end{lemma}
\begin{proof}
First smooth the occupation measure continuously:
\[
 \rho_t(E)=\int\chi(x)\varphi_t(E-X(x))\,dx.
\]
The convolution of two Gaussian densities, followed by expectation over the Gaussian difference $X(x)-X(y)$, gives
\begin{equation}\label{eq:mixed-continuum}
 \EE\langle\rho_t,\rho_s\rangle=C_{\sqrt{t^2+s^2}}.
\end{equation}
By \eqref{eq:continuum-convolution}, $\rho_t$ is Cauchy in $L^2(\Omega\times\RR)$ as $t\downarrow0$. Its limit is a density of the occupation measure. To see this identification, test against a compactly supported continuous function. Approximate-identity convergence identifies the limit of the smoothed occupation integrals, while product $L^2$ convergence identifies the limit against the putative density. Take these identities simultaneously on a countable dense collection of tests on successive compact intervals. They determine the same measure almost surely. In particular,
\begin{equation}\label{eq:density-norm}
 \EE\|\rho_\chi\|_2^2=C_0.
\end{equation}

Two grid quadratures now suffice. Gaussian convolution gives
\begin{align}
 A_{h,b}:=\EE\|\widehat\rho_{h,b}\|_2^2
 &=h^{2d}\sum_{m,n}\chi(hm)\chi(hn)G_{\sqrt2b}(hm,hn),
 \label{eq:quadrature-A}\\
 B_{h,b}:=\EE\langle\widehat\rho_{h,b},\rho_\chi\rangle
 &=h^d\sum_m\chi(hm)\int\chi(y)G_b(hm,y)\,dy.
 \label{eq:quadrature-B}
\end{align}
On the diagonal in \eqref{eq:quadrature-A}, the kernel is defined by its actual value
\[
 G_{\sqrt2b}(x,x)=\frac{1}{2\sqrt\pi b}.
\]
The passage from the smoothed density to \eqref{eq:quadrature-B} follows from product $L^2$ convergence and the integrable bound in Lemma~\ref{lem:kernel}. We claim
\begin{equation}\label{eq:quadrature-errors}
 |A_{h,b}-C_{\sqrt2b}|\le C(h^2+h^d/b),
 \qquad
 |B_{h,b}-C_b|\le Ch^2.
\end{equation}

Partition $\RR^d$ into centred cubes of side $h$. Include all cubes meeting the support of $\chi$, even if their centres lie outside that support. For a pair of centres separated by more than a fixed sufficiently large multiple of $h$, expand $\chi(x)\chi(y)G_t(x,y)$ to first order about the pair of centres. The linear terms integrate to zero on the two centred cubes. By \eqref{eq:kernel-derivatives}, the error for this pair is at most
\[
 Ch^{2d+2}|hm-hn|^{-3}.
\]
The compactly supported sum of $h^{2d}|hm-hn|^{-3}$ over far pairs is bounded uniformly in $h$. Indeed, for a fixed centre the number of partners in the shell $kh\le|hm-hn|<(k+1)h$ is $O(k^{d-1})$, and
\begin{equation}\label{eq:annular-sum}
 h^d\sum_{1\le k\le C/h}k^{d-1}(kh)^{-3}
 =O\left(h^{d-3}\sum_{1\le k\le C/h}k^{d-4}\right)=O(1).
\end{equation}
This includes $d=4$. The far-pair quadrature error is therefore $O(h^2)$.

There are $O(h^{-d})$ pairs of centres within a fixed multiple of $h$. Distinct such centres have kernel value $O(h^{-1})$, so their total sampled contribution is $O(h^{d-1})$. The corresponding continuum contribution is bounded by integration of $C|x-y|^{-1}$ over $|x-y|\le Ch$, also $O(h^{d-1})$. The actual lattice diagonal contributes $O(h^d/b)$ and must be kept separately. Since $d\ge4$, the off-diagonal near contributions are absorbed by $O(h^2)$. This proves the first estimate in \eqref{eq:quadrature-errors}.

For the mixed quadrature \eqref{eq:quadrature-B}, split the $y$-integral into a ball of radius $Ch$ about each grid centre and its complement, with $C$ larger than the cell diameter constant. Before and after replacing the sampled $x$ by an integral over its cell, the near contribution is $O(h^{d-1})$ after summing in $x$. In the latter integral, enlarge the $y$-ball once more to account for motion of $x$ within its cell. On the complement, midpoint cancellation in $x$ and the second-derivative bound give an $O(h^2)$ error after integrating the locally integrable majorant $|x-y|^{-3}$. There is no point diagonal in this mixed term. This proves the second estimate.

Finally,
\[
 \EE\|\widehat\rho_{h,b}-\rho_\chi\|_2^2
 =A_{h,b}-2B_{h,b}+C_0.
\]
Insert \eqref{eq:quadrature-errors} and \eqref{eq:continuum-convolution}. The resulting bound is \eqref{eq:occupation-estimate}.
\end{proof}

\section{Independent innovations in the sampled vector}

The desired decomposition is a statement about a finite Gaussian vector, not a decomposition into two independent stationary fields. The relevant matrix inequality follows by integrating over just one frequency cube. Its size controls a second scale: the standard deviation $\beta h^r$ of the independent part lies between the action mesh $h$ and the mean energy spacing $h^d$ as $h$ tends to zero.

The power of $h$ in the next lemma is also a special case of
Schaback's stability estimate for scattered sites
\cite[Theorem~3.1, (3.5)--(3.8)]{Schaback}. At separation comparable
to $h$, that estimate bounds the least eigenvalue below by a constant
times $h^{-d}\inf_{|\xi|\le C/h} f(\xi)$, which here is of order
$h^{2r}$. The grid proof below gives an explicit constant. Neither
estimate by itself addresses the dependence between quantization levels.

\begin{lemma}\label{lem:covariance-floor}
For any finite set of distinct integer grid indices and $0<h\le1$, its sampled covariance matrix satisfies
\begin{equation}\label{eq:covariance-floor}
 \mathsf C_h=(\varepsilon^2K(h(m-n)))_{m,n}
 \succeq c_*h^{2r}\Id,
\end{equation}
where
\[
 c_*=\varepsilon^2c_{d,r}(2\pi)^d
 (1+d\pi^2)^{-r-d/2}>0.
\]
\end{lemma}
\begin{proof}
For a finite real vector $(a_m)$, the spectral representation gives
\[
 a^T\mathsf C_ha
 =\varepsilon^2\int_{\RR^d}f(\xi)
 \left|\sum_m a_me^{ihm\cdot\xi}\right|^2\,d\xi.
\]
Restrict the integral to $[-\pi/h,\pi/h]^d$. On this cube,
\[
 f(\xi)\ge c_{d,r}(1+d\pi^2)^{-r-d/2}h^{2r+d}.
\]
Orthogonality of the distinct integer frequencies gives
\[
 \int_{[-\pi/h,\pi/h]^d}
 \left|\sum_m a_me^{ihm\cdot\xi}\right|^2\,d\xi
 =(2\pi/h)^d\sum_m a_m^2.
\]
Their product proves \eqref{eq:covariance-floor}.
\end{proof}

Fix
\begin{equation}\label{eq:bandwidth}
 \beta^2=\tfrac12\min(1,c_*),\qquad b_h=\beta h^r.
\end{equation}
On the full finite grid $\{0,\ldots,N\}^d$, we can write
\begin{equation}\label{eq:innovation-decomposition}
 X(hm)=Y_{h,m}+b_hZ_{h,m},
\end{equation}
where, at each fixed $h$, the $Z_{h,m}$ are independent standard Gaussian variables and are independent of the entire residual vector $Y_h$. The residual vector has mean $(q(hm))_m$ and covariance $\mathsf C_h-b_h^2\Id$.

We use an explicit coupling to retain the original field across all scales. Given its sampled vector $X$, add a centred Gaussian vector $\eta_h$, independent of the field, with covariance
\[
 b_h^2\Id-b_h^4\mathsf C_h^{-1}.
\]
This matrix is positive semidefinite by \eqref{eq:covariance-floor} and \eqref{eq:bandwidth}. Set
\begin{equation}\label{eq:coupling}
 B_h=b_h^2\mathsf C_h^{-1}(X-q)+\eta_h,
 \qquad Y_h=X-B_h.
\end{equation}
Then
\[
 \Cov(B_h)=b_h^2\Id,\qquad
 \Cov(X,B_h)=b_h^2\Id,\qquad
 \Cov(Y_h,B_h)=0.
\]
Joint Gaussianity gives \eqref{eq:innovation-decomposition} with $Z_h=B_h/b_h$. Carry out this construction for the countably many $h=1/N$, adding auxiliary vectors on a product extension of the original probability space. No independence between different scales is needed.

\begin{lemma}\label{lem:intensity}
The conditional intensity with cutoff,
\begin{equation}\label{eq:intensity}
 \mu_h(E)=h^d\sum_m\chi(hm)\varphi_{b_h}(E-Y_{h,m}),
\end{equation}
satisfies
\begin{equation}\label{eq:intensity-estimate}
 \EE\|\mu_h-\rho_\chi\|_2^2
 \le C\left(h^2+b_h^2+\frac{h^d}{b_h}\right).
\end{equation}
\end{lemma}
\begin{proof}
Write $b=b_h$ temporarily. Since $b\le h$, Lemma~\ref{lem:occupation} applies to $\widehat\rho_{h,b}$. Its conditional expectation given $Y_h$ is
\begin{equation}\label{eq:conditional-profile}
 W_h(E)=h^d\sum_m\chi(hm)\varphi_{\sqrt2b}(E-Y_{h,m}).
\end{equation}
Conditional independence of the innovations removes all distinct-index covariance terms. Hence
\begin{equation}\label{eq:conditional-variance}
 \EE\|\widehat\rho_{h,b}-W_h\|_2^2
 \le h^{2d}\sum_m\chi(hm)^2\|\varphi_b\|_2^2
 \le C h^d/b.
\end{equation}

We next compare the two residual profiles $\mu_h$ and $W_h$. If $m\ne n$, the variance of $Y_{h,m}-Y_{h,n}$ equals
\[
 v(h(m-n))-2b^2\ge0.
\]
In the expansion of $\EE\|\mu_h-W_h\|_2^2$, convolution of the two profile kernels adds variances $2b^2$, $3b^2$ and $4b^2$ in the three respective terms. Their combination with this residual variance is exactly
\begin{equation}\label{eq:variance-cancellation}
 G_0(hm,hn)-2G_b(hm,hn)+G_{\sqrt2b}(hm,hn).
\end{equation}
Thus the residual vector is not being treated as an unchanged copy of the stationary field. The subtraction and the convolution widths have both been retained.

By \eqref{eq:kernel-bandwidth}, the absolute value of \eqref{eq:variance-cancellation} is at most $Cb^2|hm-hn|^{-3}$. The weighted off-diagonal grid sum is $O(b^2)$ by \eqref{eq:annular-sum}. On the diagonal, translation drops out and the exact norm is
\begin{equation}\label{eq:diagonal-norm}
 \|\varphi_b-\varphi_{\sqrt2b}\|_2^2
 =\frac{1/\sqrt2-2/\sqrt3+1/2}{\sqrt{2\pi}\,b}.
\end{equation}
It contributes $O(h^d/b)$. We have proved
\begin{equation}\label{eq:profiles}
 \EE\|\mu_h-W_h\|_2^2\le C(b^2+h^d/b).
\end{equation}

The difference $\widehat\rho_{h,b}-W_h$ has zero conditional expectation given $Y_h$, whereas $\mu_h-W_h$ is $Y_h$-measurable. They are therefore orthogonal in $L^2(\Omega\times\RR)$. Combining \eqref{eq:conditional-variance}, \eqref{eq:profiles} and \eqref{eq:occupation-estimate}, or simply applying the squared triangle inequality to these differences, proves \eqref{eq:intensity-estimate}. No independence between $\rho_\chi$ and $Y_h$ has been used.
\end{proof}

\begin{corollary}\label{cor:full-sequence}
On an event of probability one in the enlarged space,
\begin{equation}\label{eq:l2-as}
 \|\mu_{1/N}-\rho_\chi\|_2\longrightarrow0
 \qquad(N\to\infty).
\end{equation}
\end{corollary}
\begin{proof}
Substituting \eqref{eq:bandwidth} into \eqref{eq:intensity-estimate} gives
\[
 \EE\|\mu_{1/N}-\rho_\chi\|_2^2
 \le C(N^{-2}+N^{-2r}+N^{-(d-r)}).
\]
All three exponents exceed one by \eqref{eq:range}. Tonelli's theorem shows that the sum of these squared norms is finite almost surely, which proves the assertion. For the concrete choice $d=4$, $r=5/2$, the three terms are $N^{-2}$, $N^{-5}$ and $N^{-3/2}$.
\end{proof}

\section{A void law for one fixed Hamiltonian}

Let $\delta=h^d$, $n_h=(N+1)^d$, and let $J\subset[a_0,b_0]$ be an interval. For $\ell\ge0$, define the bounded functional
\begin{equation}\label{eq:raw-void}
 Z_h(J,\ell)=\int_J
 \one\{X(hm)\notin(E,E+\ell\delta]\text{ for every }m\}\,dE,
\end{equation}
where $m$ runs over the full grid $\{0,\ldots,N\}^d$. We first compare it with the conditional intensity without cutoff,
\[
 \mu_h^{\mathrm{all}}(E)=\delta\sum_m\varphi_{b_h}(E-Y_{h,m}).
\]

Conditionally on the residual vector, the number of levels in a fixed energy window is a sum of independent Bernoulli variables with unequal success probabilities. This is the setting of Le Cam's Poisson approximation \cite[Theorem~1]{LeCam}. We need only the probability of zero successes. The product estimate below gives the corresponding error after integration in the window origin; it does not require a uniform pointwise bound on the total conditional intensity.

\begin{lemma}\label{lem:conditional-void}
For each fixed $\ell\ge0$, uniformly over the residual vector,
\begin{equation}\label{eq:conditional-void-bound}
 \left|\EE[Z_h(J,\ell)\mid Y_h]
       -\int_J e^{-\ell\mu_h^{\mathrm{all}}(E)}\,dE\right|
 \le C_{\ell,d}\frac{\delta}{b_h}.
\end{equation}
The right side tends to zero as $h=1/N\to0$.
\end{lemma}
\begin{proof}
The case $\ell=0$ is immediate. For $\ell>0$, set
\[
 p_m(E)=\int_0^{\ell\delta}\varphi_{b_h}(E+t-Y_{h,m})\,dt,
 \qquad S(E)=\sum_m p_m(E).
\]
Conditional independence in \eqref{eq:innovation-decomposition} gives the exact product
\begin{equation}\label{eq:product-void}
 \EE[Z_h(J,\ell)\mid Y_h]=\int_J\prod_m(1-p_m(E))\,dE.
\end{equation}
The elementary bounds
\[
 p_*:=\sup_{m,E}p_m(E)\le\frac{\ell\delta}{\sqrt{2\pi}b_h}=o(1),
 \qquad
 \int_{\RR}S(E)\,dE=n_h\ell\delta\le2^d\ell
\]
hold for every residual vector. Once $p_*\le1/2$, expansion of $\log(1-p)$ gives
\begin{equation}\label{eq:product-error}
 0\le e^{-S(E)}-\prod_m(1-p_m(E))\le2p_*S(E).
\end{equation}
Indeed, the sum of the remainders $-\log(1-p_m)-p_m$ is at most $2p_*S$, and $1-e^{-u}\le u$ for $u\ge0$. Integrating \eqref{eq:product-error} costs $O_{\ell,d}(\delta/b_h)$.

The Gaussian derivative has $L^1$ norm $\|\varphi_b'\|_1=\sqrt{2/\pi}/b$. Thus
\begin{align}\label{eq:translation-error}
 \int_{\RR}|S(E)-\ell\mu_h^{\mathrm{all}}(E)|\,dE
 &\le\sum_m\int_0^{\ell\delta}
       \|\varphi_{b_h}(\,\cdot+t)-\varphi_{b_h}\|_1\,dt\notag\\
 &\le\sum_m\int_0^{\ell\delta}\frac{Ct}{b_h}\,dt
 \le C_{\ell,d}\frac{\delta}{b_h}.
\end{align}
Since $u\mapsto e^{-u}$ is $1$-Lipschitz on $[0,\infty)$, \eqref{eq:product-void}--\eqref{eq:translation-error} imply \eqref{eq:conditional-void-bound}. Finally, $\delta/b_h=\beta^{-1}h^{d-r}\to0$.
\end{proof}

\begin{lemma}\label{lem:cutoff}
There is a probability-one event in the enlarged space on which both
\begin{equation}\label{eq:max-innovation}
 \max_m|b_hZ_{h,m}|\longrightarrow0
\end{equation}
and \eqref{eq:l2-as} hold. On its intersection with $\mathcal G$,
\begin{equation}\label{eq:all-intensity}
 \|\mu_h^{\mathrm{all}}-\rho_H\|_{L^1([a_0,b_0])}\longrightarrow0.
\end{equation}
\end{lemma}
\begin{proof}
For every $c>0$, a union bound for the standard Gaussian marginals gives
\[
 \PP\{\max_m|b_hZ_{h,m}|>c\}
 \le2n_h\exp(-c^2/(2b_h^2)).
\]
This is summable over all $N$. Borel--Cantelli for the countable thresholds $c=1/k$ proves \eqref{eq:max-innovation}. Intersect this event with that of Corollary~\ref{cor:full-sequence}; both conclusions are needed below.

If $\chi(hm)\ne1$, then $|hm-I_c|>1/4$. On $\mathcal G$,
\[
 X(hm)\ge1/16-\varepsilon B_0=b_0+c_0,
 \qquad c_0=1/16-\varepsilon B_0-b_0>0.
\]
By \eqref{eq:max-innovation}, eventually the corresponding residual values $Y_{h,m}$ lie above $b_0+c_0/2$. Since $n_h\delta\le2^d$, Gaussian tail bounds give, uniformly on the energy band,
\begin{equation}\label{eq:cutoff-tail}
 0\le\mu_h^{\mathrm{all}}(E)-\mu_h(E)
 \le Cb_h^{-1}\exp(-c/b_h^2)\longrightarrow0.
\end{equation}
On this band the $L^2$ density $\rho_\chi$ agrees almost everywhere with the classical density; we use its positive $C^1$ representative $\rho_H$. Applying Cauchy--Schwarz to \eqref{eq:l2-as} on the finite band and then using \eqref{eq:cutoff-tail} proves \eqref{eq:all-intensity}.
\end{proof}

\begin{lemma}\label{lem:concentration}
For fixed $J$ and $\ell$,
\begin{equation}\label{eq:void-variance}
 \EE\left|Z_h(J,\ell)-\EE[Z_h(J,\ell)\mid Y_h]\right|^2
 \le C_{\ell,d}h^d.
\end{equation}
The difference tends to zero almost surely along all $h=1/N$.
\end{lemma}
\begin{proof}
Given $Y_h$, expose the independent innovations one at a time. Replacing one sampled point can alter emptiness only for origins in the union of its old and new intervals of influence. Each has length $\ell\delta$, so the change in \eqref{eq:raw-void} is at most $2\ell\delta$. The associated conditional Doob martingale therefore has increments bounded in absolute value by $2\ell\delta$. Their orthogonality gives conditional variance at most
\[
 4\ell^2n_h\delta^2\le C_{\ell,d}h^d.
\]
Taking expectations proves \eqref{eq:void-variance}. The upper bounds are summable in $N$. Tonelli's theorem shows that the sum of the squared deviations is finite almost surely, which gives the claimed convergence.
\end{proof}

\begin{proposition}\label{prop:raw-void}
Under the conditioned law, almost surely, simultaneously for every interval $J\subset[a_0,b_0]$ and every $\ell\ge0$,
\begin{equation}\label{eq:raw-void-limit}
 Z_{1/N}(J,\ell)\longrightarrow\int_J e^{-\ell\rho_H(E)}\,dE.
\end{equation}
\end{proposition}
\begin{proof}
First use rational interval endpoints and rational nonnegative lengths. Intersect the countably many probability-one events in Corollary~\ref{cor:full-sequence} and Lemmas~\ref{lem:cutoff} and \ref{lem:concentration}, along with sample regularity. On the intersection with $\mathcal G$, Lemma~\ref{lem:conditional-void} and \eqref{eq:all-intensity} give the proposed limit for the conditional expectation. The map $u\mapsto e^{-\ell u}$ is Lipschitz on $[0,\infty)$, so only $L^1$ convergence of the intensity is needed. Lemma~\ref{lem:concentration} gives the same limit for the actual void functional.

Extend to all real lengths by monotonicity in $\ell$ and continuity of the limiting integral. Extend the interval endpoints by
\[
 |Z_h(J,\ell)-Z_h(J',\ell)|\le|J\mathbin\triangle J'|.
\]
These extensions take place on a single event. They allow later choices of lengths depending on the already fixed sample $H$.

The countable formulation of \eqref{eq:raw-void-limit}, with the classical density on $\mathcal G$, is measurable from the original field alone. Its failure has probability zero on $\mathcal G$ in the enlarged space, hence also under the original field law. Conditioning on $\mathcal G$ now proves the proposition. At no point is independence asserted after this conditioning.
\end{proof}

The variable density in the exponent of \eqref{eq:raw-void-limit} is essential. The raw energy scale has local intensity $\rho_H(E)$; a constant limiting intensity appears only after unfolding.

\section{Unfolding and the passage to neighbouring gaps}

Fix a sample in the probability-one event of Proposition~\ref{prop:raw-void} and Lemma~\ref{lem:weyl}, under the conditioned law. Write
\[
 \Theta_H=V_H(b_0)-V_H(a_0),\qquad L_N=\delta^{-1}\Theta_H.
\]
For the unfolded band levels in \eqref{eq:unfolding}, define
\begin{equation}\label{eq:unfolded-void}
 \mathcal V_N(s)=\frac1{L_N}\int_0^{L_N}
 \one\{x_{N,j}\notin(u,u+s]\text{ for every }j\}\,du.
\end{equation}

\begin{proposition}\label{prop:unfolded-void}
For every $s\ge0$,
\begin{equation}\label{eq:unit-void}
 \mathcal V_N(s)\longrightarrow e^{-s}.
\end{equation}
\end{proposition}
\begin{proof}
There is nothing to prove for $s=0$. For $s>0$ and origins whose unfolded windows stay inside the band, define $T_{h,s}(E)$ by
\[
 V_H(T_{h,s}(E))-V_H(E)=s\delta.
\]
Since $\rho_H$ is positive and $C^1$, the inverse-function expansion is uniform on the required range:
\begin{equation}\label{eq:inverse-window}
 \frac{T_{h,s}(E)-E}{\delta}
 =\frac{s}{\rho_H(E)}+O_{H,s}(\delta).
\end{equation}
The excluded right-edge origins have unfolded length at most $s$, hence normalized measure at most $s/L_N$. Their energy-origin length is at most $s\delta/\min\rho_H$. There is no analogous loss at the left endpoint because the windows point to the right.

Under $u=\delta^{-1}(V_H(E)-V_H(a_0))$, the normalized origin measure becomes $\rho_H(E)\,dE/\Theta_H$. To handle this weight and the varying window, partition $[a_0,b_0]$ into finitely many intervals $J_k$ and write
\[
 \rho_k^- =\min_{J_k}\rho_H,\qquad \rho_k^+=\max_{J_k}\rho_H.
\]
For any fixed $\zeta>0$, \eqref{eq:inverse-window} gives, for all sufficiently large $N$,
\[
 \frac{s}{\rho_k^+}-\zeta
 \le\frac{T_{h,s}(E)-E}{\delta}
 \le\frac{s}{\rho_k^-}+\zeta
 \quad(E\in J_k)
\]
whenever the window stays inside the band. Monotonicity of emptiness in its length gives the lower contribution
\[
 \rho_k^- Z_h(J_k,s/\rho_k^-+\zeta)
\]
and the upper contribution
\[
 \rho_k^+ Z_h(J_k,\max(0,s/\rho_k^+-\zeta)).
\]
Using the full interval $J_k$ in these expressions changes the comparison on the last cell only by $O_{H,s}(\delta)$, from the right-edge energy origins just excluded. The same error accounts for restoring those origins in \eqref{eq:unfolded-void}. It tends to zero after division by the fixed $\Theta_H$.

Apply Proposition~\ref{prop:raw-void} to this finite collection of path-dependent intervals and lengths. For the fixed sample this is permitted because that proposition holds simultaneously for all of them. First let $N\to\infty$. Then refine the partition and let $\zeta\downarrow0$. Uniform continuity and strict positivity of $\rho_H$ make both bounds converge to
\[
 \int_{a_0}^{b_0}\rho_H(E)e^{-s}\,dE=\Theta_He^{-s}.
\]
Dividing by $\Theta_H$ proves \eqref{eq:unit-void}.
\end{proof}

Choosing a uniformly random origin and choosing a uniformly random gap are different experiments. A gap of length $g$ contributes $(g-s)_+$ possible origins for an empty window of length $s$, whereas it contributes $\mathbf1_{\{g>s\}}$ to the gap tail. The derivative in the next lemma removes the length bias. It is an interval version of the void-to-gap relation in \cite[Proposition~3]{MinamiRIMS} and \cite[Theorem~2.2]{MarklofVoid}.

\begin{lemma}\label{lem:stop-loss}
Let $0<y_1<\cdots<y_M<L$, put $y_0=0$ and $y_{M+1}=L$, and define $g_j=y_{j+1}-y_j$ for $0\le j\le M$. Set
\[
 W_L(s)=\frac1L\sum_{j=0}^M(g_j-s)_+.
\]
Then
\begin{equation}\label{eq:stop-loss-identity}
 \frac1L\int_0^L
 \one\{\{y_1,\ldots,y_M\}\cap(u,u+s]=\varnothing\}\,du
 =W_L(s)+\frac{\min(g_M,s)}L.
\end{equation}
The function $W_L$ is convex and its right derivative satisfies
\begin{equation}\label{eq:gap-tail}
 -W_L'(s+)=\frac1L\#\{0\le j\le M:g_j>s\}.
\end{equation}
For a sequence of such arrays, suppose $L\to\infty$, $M/L\to1$, and the left side of \eqref{eq:stop-loss-identity} tends to $e^{-s}$ for every $s\ge0$. Then the empirical distribution of the internal gaps tends to $1-e^{-s}$ at every $s\ge0$.
\end{lemma}
\begin{proof}
In every gap except the final padded gap, the origins of empty intervals have total length $(g_j-s)_+$. In the final gap no internal point lies to the right, so its entire length $g_M$ contributes. Since $g_M=(g_M-s)_++\min(g_M,s)$, this proves \eqref{eq:stop-loss-identity}. The endpoint term is bounded by $s/L$.

Each function $(g_j-s)_+$ is convex. Its right derivative is $-1$ for $s<g_j$ and $0$ for $s\ge g_j$, so \eqref{eq:gap-tail} counts strict exceedances even at a gap length. The hypotheses and the endpoint bound give $W_L(s)\to e^{-s}$. For $s>0$ and $0<t<s$, convexity implies
\[
 \frac{W_L(s)-W_L(s-t)}t
 \le W_L'(s+)
 \le\frac{W_L(s+t)-W_L(s)}t.
\]
Let $L\to\infty$ at fixed $s,t$, then let $t\downarrow0$. Both secants converge to $-e^{-s}$. Thus the tail count in \eqref{eq:gap-tail}, divided by $L$, tends to $e^{-s}$. Deleting the two padded gaps changes the count by at most two, and $(M-1)/L\to1$. This gives the asserted internal-gap distribution for $s>0$. At zero it follows from strict ordering.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:weyl} proves simplicity, endpoint avoidance and the stated count. It also gives $M_N/L_N\to1$, with $L_N\to\infty$. Proposition~\ref{prop:unfolded-void} gives the void limit for the unfolded band spectrum. Apply Lemma~\ref{lem:stop-loss} to that spectrum. Its internal-gap conclusion is exactly \eqref{eq:gap-law}.
\end{proof}

\subsection{The scope of the probabilistic conclusion}
An exponential law for individual gaps does not by itself imply
independence of successive gaps. For example, use the positive gaps
$g_1,g_1,g_2,g_2,\ldots,g_n,g_n$ with
$g_j=-\log((j-1/2)/n)$. Their empirical law tends to the
mean-one exponential law by midpoint sampling, but at least half
of all consecutive gap pairs have identical entries. No pair of
independent exponential variables has this property.

The proof uses bounded empty-interval functionals and establishes the actual neighbouring-gap law. The single-interval void calculation is not a proof of convergence of the whole point process. Section~\ref{sec:process} proves that stronger weak convergence by testing general Laplace functionals. A small proportion of points can disproportionately affect high moments. The fixed-order factorial correlations require the separate density bounds of Section~\ref{sec:pairs}.

Both inequalities in \eqref{eq:range} have separate purposes. The condition $r>2$ supplies two continuous derivatives; $r<d-1$ makes the diagonal contribution $N^{-(d-r)}$ summable along every integer. In dimension three the two conditions are incompatible. The polynomial spectral tail is also what supplies \eqref{eq:covariance-floor}; no corresponding assertion is made here for analytic Gaussian laws.

Finally, the theorem concerns the exact functional calculus \eqref{eq:exact-quantization}. Its mean raw spacing is of order $h^d$, whereas an $O(h)$ principal-symbol error is much larger. The coherent-state calculation therefore does not transfer the result to a different quantization. These restrictions are part of the theorem's mathematical content.

\section{The local process and consecutive gaps}\label{sec:process}

Choosing an origin uniformly in unfolded volume makes the nearby levels
a point process on $\RR$, even for a fixed sample $H$. Choosing the
origin instead at a uniformly selected level gives a different law.

\begin{theorem}\label{thm:local}
Under the assumptions of Theorem~\ref{thm:main}, almost surely in the
conditioned Hamiltonian, both of the following limits hold along all
positive integers $N$. Write $L_N=N^d\Theta_H$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $U_N$ is uniform on $[0,L_N]$, the law of
$\eta_N=\sum_{j=1}^{M_N}\delta_{x_{N,j}-U_N}$ converges weakly, for
the vague topology on locally finite point measures, to a homogeneous
Poisson process $\Pi$ of intensity one on $\RR$.
\item For $N$ large, let $J_N$ be uniform on $\{1,\ldots,M_N\}$. The point measure rooted at this level satisfies
\[
 \sum_{j=1}^{M_N}\delta_{x_{N,j}-x_{N,J_N}}
 \ \Longrightarrow\ \delta_0+\Pi
\]
in law. In particular, for every fixed $k\ge1$, the empirical
law of the vectors of $k$ successive internal gaps, using the
$M_N-k$ admissible starting indices, converges to the product of $k$
mean-one exponential laws.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Raw-energy Laplace functionals.}
First work on the enlarged unconditioned probability space of the
innovation decomposition. Let $\phi\ge0$ be a compactly supported
Lipschitz function, put $g=1-e^{-\phi}$, $A=\int_{\RR}g$, and write
$E_m=X(hm)$. For an interval $J$ in the band set
\[
 B_h(J,\phi)=\int_J\exp\left\{-\sum_m\phi((E_m-E)/\delta)\right\}\,dE .
\]
All grid indices are used at this stage. In the conditional expectation
given $Y_h$, the integrand is the product of $1-p_m(E)$, where
\[
 p_m(E)=\delta\int g(t)\varphi_{b_h}(E+\delta t-Y_{h,m})\,dt.
\]
Uniformly in the residual vector,
\[
 \sup_{m,E}p_m(E)\le\frac{A\delta}{\sqrt{2\pi}b_h}\longrightarrow0,
 \qquad \sum_m\int_\RR p_m(E)\,dE=n_h\delta A .
\] Consequently replacing the product by
$\exp(-\sum_m p_m)$ costs $O_\phi(\delta/b_h)$ in $L^1(J)$:
use $|\log(1-p)+p|\le 2p^2$ for $0\le p\le1/2$.
By the $L^1$ translation bound for the Gaussian density,
\[
 \int_\RR\left|\sum_m p_m(E)-A\mu_h^{\rm all}(E)\right|\,dE
 \le n_h\delta^2\|\varphi_{b_h}'\|_1\int |t|g(t)\,dt
 =O_\phi(\delta/b_h).
\]
Changing one level alters $B_h$ by at most $2\delta A$, by factoring
off the other terms and integrating the old and new translated $g$.
The conditional bounded-differences argument of
Lemma~\ref{lem:concentration} gives variance $O_\phi(n_h\delta^2)$,
summable over $N$. Combining almost-sure concentration with
\eqref{eq:all-intensity}, on $\mathcal G$ we obtain
\begin{equation}\label{eq:raw-laplace}
 B_h(J,\phi)\longrightarrow\int_J e^{-A\rho_H(E)}\,dE.
\end{equation}

Initially take rational intervals and nonnegative polygonal test
functions with rational vertices and compact support. Changing $J$
costs at most the measure of its symmetric difference. Changing $\phi$
to another nonnegative test $\psi$ costs at most
$n_h\delta\|\phi-\psi\|_1$, since $e^{-s}$ is $1$-Lipschitz for
$s\ge0$. The right side of \eqref{eq:raw-laplace} is continuous
under these approximations as well. Thus all intervals and all
nonnegative compact Lipschitz tests, including arbitrary positive
dilations of a fixed test, are available on one event. Its countable
formulation on $\mathcal G$ only involves the original field, so the
conclusion passes to the conditioned law exactly as in
Proposition~\ref{prop:raw-void}.

\emph{True unfolding.}
Fix such a field and a test $\phi$ supported in $[-S,S]$. The
unfolded origin corresponds to an energy $E$ with probability density
$\rho_H(E)/\Theta_H$ on the band. Write $m_0=\min\rho_H>0$ there,
and take $K> S/m_0$. Discard origins within $K\delta$ of either
energy endpoint, at total cost $O_{H,\phi}(\delta)$ in a bounded
functional. Only offsets $t=(E_m-E)/\delta$ with $|t|\le K$ can
contribute to the unfolded test: on the band $|V_H(E_m)-V_H(E)|\ge
m_0|E_m-E|$. Conversely all such raw offsets, for retained origins,
come from levels inside the band.

Partition the band into finitely many cells $J$, take any
$\lambda_J\in\rho_H(J)$, and put
$\omega=\max_J\operatorname{osc}_J\rho_H$. For the relevant offsets
Taylor's formula on the band gives
\[
 \left|\delta^{-1}(V_H(E_m)-V_H(E))-\lambda_J t\right|
 \le K\omega+\tfrac12\|\rho_H'\|_\infty K^2\delta
 \qquad(E\in J).
\]
After summing the pointwise Lipschitz errors and integrating over
\emph{all} cells, the cost in the Laplace functional is
$O_{H,\phi}(\omega+\delta)$: indeed
\[
 \int\sum_m\one_{\{|E_m-E|\le K\delta\}}\,dE\le2Kn_h\delta.
\]
Replacing the origin weight $\rho_H$ on a cell by $\lambda_J$ costs
$O_H(\omega)$ over the whole band. For a fixed partition,
\eqref{eq:raw-laplace} at $\phi(\lambda_J\,\cdot)$ now gives the
weighted sum
\[
 \Theta_H^{-1}\sum_J\lambda_J
    \int_J\exp\{-A\rho_H(E)/\lambda_J\}\,dE
\]
up to an error of size $O_{H,\phi}(\omega)$ in the limit.
Refining the partition yields $e^{-A}$. This is the unit Poisson
Laplace functional \cite[Theorem~3.9]{LastPenrose}. For clarity, the
laws are tight for the vague topology: for a compact interval $I$,
$\EE_{U_N}\eta_N(I)\le |I|M_N/L_N$, uniformly bounded, and applying
Markov's inequality to an increasing sequence of compact intervals
gives tightness. The Laplace integrals for compact Lipschitz tests
determine any subsequential limit, by uniform approximation on compacts.
This proves (i).

\emph{Rooting at a level.}
Put $D_N=\eta_N([0,1))$. By (i) it converges in law to a
$\operatorname{Poisson}(1)$ variable, since the limit puts no point at
either endpoint. Its mean is at most $M_N/L_N\to1$; truncation and
convergence in distribution give the opposite liminf. Thus
$(D_N)$ is uniformly integrable. For a bounded continuous function
$F$ of a point measure, write $\theta_x$ for translation of the origin
to $x$. The statistic
$\sum_{x\in\eta\cap[0,1)}F(\theta_x\eta)$ is continuous at simple
measures with no points at the two endpoints: the finitely many points
of the interval can be matched individually and translation is
continuous. By truncation using $D_N$, its expectations converge.
The limiting expectation is $\EE F(\Pi+\delta_0)$ by the
Mecke formula \cite[Theorems~4.1 and~9.4]{LastPenrose}.

For the finite arrays the expectation is
\[
 L_N^{-1}\sum_j w_jF\Bigl(\sum_i\delta_{x_{N,i}-x_{N,j}}\Bigr),
 \qquad w_j=|[x_{N,j}-1,x_{N,j}]\cap[0,L_N]|\le1 .
\]
The total missing weight divided by $L_N$ is
$M_N/L_N-\EE D_N\to0$; replacing the weights by one and the divisor
by $M_N$ therefore does not change the limit. This proves the rooted
convergence. At a configuration with a distinguished simple point at
zero, no other point arbitrarily close to it, and infinitely many points
to its right, the vector of the first $k$ forward gaps is continuous
\emph{among configurations rooted at zero}. The limiting process
satisfies these properties almost surely. Its positive points are the
arrival times of a rate-one Poisson process. The last $k$ unusable
indices have proportion $k/M_N\to0$, giving (ii).
\end{proof}

The conclusions concern weak laws of local configurations. They do not
by themselves give convergence of second or higher factorial moments: the argument
passes bounded Laplace tests and uses uniform integrability only for
the first count in the rooting step.

\subsection{Moments of gap lengths}
Weak convergence does not control the contribution of rare long gaps.
Here the rate in the occupation-density estimate gives a range
of moments strictly beyond the mean.
\begin{corollary}\label{cor:gap-moment}
Write $a=\min(2,d-r)$ and $G_{N,j}=x_{N,j+1}-x_{N,j}$.
Almost surely in the conditioned ensemble, for
$1\le p<1+(a-1)/(d-1)$,
\[
 \frac1{M_N-1}\sum_{j<M_N}G_{N,j}^{p}\longrightarrow\Gamma(1+p).
\]
For each fixed $k$, the empirical $k$-gap law of
Theorem~\ref{thm:local} also converges in $p$-Wasserstein distance,
that is, weakly with convergence of its $p$th absolute norm moment.
\end{corollary}
\begin{proof}
Take the full raw band $J=[a_0,b_0]$ and let $Z_h(J,\ell)$ be
\eqref{eq:raw-void}. Fix $0<\kappa<a-1$. By
\eqref{eq:intensity-estimate} and summation,
$\|\mu_{1/N}-\rho_\chi\|_2^2=o(N^{-\kappa})$ almost surely.
On $\mathcal G$, $\rho_\chi=\rho_H\ge m>0$ on a fixed
neighbourhood of $J$, by Lemma~\ref{lem:band} and the cutoff.
For $1\le\ell\le2(\log N)^2$ the interval $[E,E+\ell\delta]$
stays in that neighbourhood for $E\in J$ and large $N$.
The sum of the individual conditional hit probabilities in
\eqref{eq:product-void} is at least $\ell$ times the average of
$\mu_h$ on this interval, because $0\le\chi\le1$.
Except for a set of origins of measure at most
$4m^{-2}\|\mu_h-\rho_\chi\|_2^2$, this average is at least $m/2$:
averaging translates contracts the $L^2$ norm. Thus the
conditional product, integrated over $J$, is bounded by
$|J|e^{-m\ell/2}+o(N^{-\kappa})$ on this event.

The unconditional squared deviation of the actual void volume from
this conditional mean is at most $4n_h\ell^2\delta^2$, as in
Lemma~\ref{lem:concentration}. Chebyshev's inequality and summation
over dyadic $\ell\le2(\log N)^2$ show that all these deviations are
eventually at most $N^{-\kappa}$ almost surely: the probability sum
is bounded by a constant times
$\sum_N N^{2\kappa-d}(1+\log N)^4<\infty$.
Monotonicity in $\ell$ now gives, uniformly for
$1\le\ell\le(\log N)^2$,
\[
 Z_h(J,\ell)\le C_H e^{-c_H\ell}+O_H(N^{-\kappa}).
\]
Concentration here was under the unconditioned law; the resulting
pathwise bound for the actual grid holds on $\mathcal G$.

Let $D=\max_J\rho_H$. Inside a raw gap $\Delta E_j$ there are
$(\Delta E_j-\delta s/D)_+$ units of raw origins with a forward
empty interval of length $\delta s/D$. These sets are disjoint
and $G_{N,j}\le D\Delta E_j/\delta$, so
\[
 \frac1{M_N-1}\sum_{j<M_N}(G_{N,j}-s)_+\le C_H Z_h(J,s/D).
\]
By the uniform counting formula \eqref{eq:weyl}, every internal
unfolded gap is $O_H(N^{d-1})$. For $p>1$ choose
$(d-1)(p-1)<\kappa<a-1$. Integrate this last stop-loss bound
against $p(p-1)s^{p-2}$ for $s\ge R$. Up to $D(\log N)^2$ the
exponential tail is $O_H(\int_R^\infty s^{p-2}e^{-c'_Hs}\,ds)$;
beyond that cutoff use monotonicity of $Z_h$. All error terms,
including the exponentially small value at the cutoff, contribute
$o_H(1)$ since $N^{(d-1)(p-1)-\kappa}\to0$. The integral on
$s\ge R$ bounds a positive constant times the empirical
$p$th moment from gaps $G_{N,j}>2R$ (integrate over
$[G_{N,j}/2,3G_{N,j}/4]$). Sending $R\to\infty$ proves uniform
integrability, hence the moment limit by the weak gap law.
Rational choices of $\kappa$ suffice simultaneously.
The case $p=1$ follows from any admissible larger exponent.
For fixed $k$, the $p$th power of the vector norm is bounded by
a constant times the sum of the coordinate $p$th powers.
Each coordinate samples a subarray omitting only $O(k)$ starting
indices, so the same uniform integrability and the joint weak law
give the vector assertion.
\end{proof}

\subsection{Stability at the spacing scale}
The scale distinction at the end of the single-gap proof can be made
sharp for unrestricted diagonal perturbations. Fix a sample satisfying
Theorems~\ref{thm:main} and~\ref{thm:local}. Suppose that perturbed real
levels $\widetilde E_{N,m}$ are matched to the original full grid with
$\max_m|\widetilde E_{N,m}-E_{N,m}|=o(\delta)$. Keep the same fixed
energy band and the same unfolding $V_H$. Then both local weak limits
in Theorem~\ref{thm:local} are unchanged, counting multiplicities if
necessary.

Indeed the number of levels changing band membership is $o(M_N)$.
For every fixed small $a>0$ these levels are eventually in the two
original energy shells of width $2a$ at the endpoints. Riemann summation
and regularity of the endpoint levels bound their limiting fraction by
$O_H(a)$; now let $a\downarrow0$. Matched levels inside the band have
unfolded displacements $o(1)$ since $\rho_H$ is bounded. For any compact
Lipschitz test $\phi\ge0$, a deleted or added point changes the
origin-averaged Laplace functional by at most
$\|\phi\|_1/L_N$, while moving a point by $v$ costs at most
$\|\phi(\cdot+v)-\phi\|_1/L_N$. Summing these bounds gives $o(1)$,
since $M_N/L_N\to1$. The count normalization also persists. The
first-moment rooting argument in Theorem~\ref{thm:local} thus still
applies, without any assertion that arbitrary perturbations preserve
simplicity.

In contrast, for every fixed $C>0$ there are simple diagonal arrays
within $C\delta$ of this same raw spectrum whose gap laws cannot tend
to the exponential law. Put $m_0=\min\rho_H>0$ on the band and
fix $0<s<2Cm_0$. A fraction tending to $1-e^{-s}>0$ of the original
internal unfolded gaps have length at most $s$. Select a disjoint set
of such adjacent pairs of size at least half the number of eligible
gaps (alternatively take the better parity of the starting index).
Inside each chosen pair, move the two unfolded levels symmetrically
inwards to distance $\min(x_{N,j+1}-x_{N,j},N^{-1})$. The new levels
remain distinct and in order. Inverting the unfolding moves either raw
level by at most $\delta s/(2m_0)<C\delta$; keep all other raw levels
fixed. A positive limiting lower proportion of gaps is now at most
$N^{-1}$, incompatible with any atom-free limiting law. These arrays
need not arise from a fixed smooth symbol. The example concerns what
can be concluded from an operator-norm error alone.

\section{Factorial correlations on the same integer grids}\label{sec:pairs}

Weak convergence of local configurations cannot alone pass the unbounded
count of nearby ordered tuples to the limit. We control this count for
every \emph{fixed} order using the finite smoothness of the Gaussian
field. Write $w_i=\chi(hi)$ and $f_i(x)=\varphi_{b_h}(x-Y_{h,i})$ on the
full grid. Thus $\mu_h=\delta\sum_iw_if_i$, with $\delta=h^d$ and
$b_h=\beta h^r$. All moment calculations precede conditioning on
$\mathcal G$.

\begin{lemma}\label{lem:local-moments}
For each fixed positive integer $p$,
\[ \sup_{x,h}\EE\mu_h(x)^p<\infty. \] On one event of probability one,
$\mu_{1/N}\to\rho_\chi$ in $L^p(J)$ for every compact interval $J$
and every such $p$.
\end{lemma}
\begin{proof}
For distinct sites $t_1,\ldots,t_\ell$ let
$s=\min(1,\frac12\min_{j<\ell}|t_\ell-t_j|)$, taking $s=1$ for
the first site. The conditional standard deviation of $X(t_\ell)$
given the preceding values is at least $cs^r$, independently of
the values or the number of sites. This is the standard Sobolev
bump lower bound for the prediction error (see Schaback
\cite[\S\S2,4,7]{SchabackBumps}); we give the Fourier calculation
for the present covariance. Take a smooth function $g$ supported
in the open unit ball with $g(0)=1$. Its translate and rescale
$g_s(t)=g((t-t_\ell)/s)$ vanishes at the other sites. For any
prediction coefficients $a_j$, Fourier inversion at these sites
and Cauchy--Schwarz give
\[
 1\le C\left(\int f(\omega)
 \left|e^{it_\ell\cdot\omega}-\sum_{j<\ell}a_je^{it_j\cdot\omega}
 \right|^2d\omega\right)^{1/2}
 \left(\int |\widehat g_s(\omega)|^2/f(\omega)\,d\omega\right)^{1/2}.
\]
The second squared integral is $O(s^{-2r})$: set $u=s\omega$,
use $|\widehat g_s(\omega)|=s^d|\widehat g(s\omega)|$, and
$f(\omega)^{-1}=C(1+|\omega|^2)^{r+d/2}$.
The first, including the fixed factor $\varepsilon^2$, is the
variance of the centred prediction error. Infimizing proves the
claim by Gaussian linear prediction. In particular the joint
density at arbitrary energy values is bounded by the product of
the bounds $Cs^{-r}$ for the successive conditional densities.

For any fixed list of at most $p$ earlier grid sites, the sum
$\delta\sum_t s(t)^{-r}$ over new sites is bounded uniformly in $h$.
Indeed, the inverse nearest-distance power is bounded by a constant
times one plus the sum of the inverse powers for the individual
earlier sites. Shells of radius $mh$ about a grid site have
$O_d((m+1)^{d-1})$ sites, and $r<d$. Iterating this bound controls
the grid sum of the joint density of any $\ell\le p$ distinct sites,
with prefactor $\delta^\ell$. In the expansion of $\mu_h(x)^p$,
partition the $p$ positions by their equal grid indices. If there
are $\ell$ distinct indices, bound the $p-\ell$ extra factors
$f_i(x)$ by $C/b_h$. Crucially, the expectation of the product of
the remaining $\ell$ densities equals the actual joint density
of the $\ell$ distinct sampled energies at $(x,\ldots,x)$:
conditionally on $Y_h$ the innovations at these sites are independent.
The weights are at most one, so a given partition contributes
at most $C_p(\delta/b_h)^{p-\ell}$. This proves the moment bound.

Let $a=\min(2,d-r)>1$ and fix $0<2\gamma<a-1$.
By \eqref{eq:intensity-estimate},
\[ \sum_N N^{2\gamma}\EE\|\mu_{1/N}-\rho_\chi\|_2^2<\infty. \]
Thus the $L^2$ error is $o(N^{-\gamma})$ almost surely.
On any fixed compact $J$, the uniform moment bound gives
$\sup_N\EE\int_J\mu_{1/N}^P<\infty$ for every finite integer $P$.
Lower semicontinuity of the $L^P(J)$ norm under $L^2$ convergence
(equivalently, take a subsequence converging almost everywhere)
and Fatou imply $\rho_\chi\in L^P(J)$ almost surely.
Markov's inequality and $\sum_N N^{-2}<\infty$ give
$\|\mu_{1/N}\|_{L^P(J)}\le N^{2/P}$ eventually almost surely.
For $p>2$, interpolate with $1/p=\theta/2+(1-\theta)/P$; taking
$P$ large gives $2(1-\theta)/P<\gamma\theta$, since
$\theta\to2/p$. Thus the error tends to zero in $L^p(J)$.
The lower exponents follow by H\"older; integer compacts and integer
exponents suffice for one common probability-one event.
\end{proof}

\begin{theorem}\label{thm:pairs}
Under the assumptions of Theorem~\ref{thm:main}, almost surely
in the conditioned Hamiltonian, for every fixed $k\ge2$ and
bounded intervals $B_2,\ldots,B_k\subset\RR$,
\[
 \frac1{L_N}\sum_{i_1,\ldots,i_k}^{\ne}
 \prod_{j=2}^k\one_{B_j}(x_{N,i_j}-x_{N,i_1})
 \longrightarrow \prod_{j=2}^k|B_j| .
\]
The sum is over ordered pairwise-distinct indices of actual band
levels. Interval endpoints may be included or omitted. In particular
$k=2$ gives ordered pair correlation.
\end{theorem}
\begin{proof}
Let $S_h$ be the raw count with prefactor $\delta$, weights
$\prod_aw_{i_a}$, anchor $E_{i_1}=X(hi_1)$ in a fixed bounded interval
$J$, and signed offsets $(E_{i_j}-E_{i_1})/\delta\in B_j$.
In its mean given $Y_h$, include first all products of densities,
even for repeated indices; the resulting integral is
\[
 \int_{J\times B_2\times\cdots\times B_k}
      \prod_{j=1}^k\mu_h(x+\delta t_j)\,dx\,dt_2\cdots dt_k,
 \qquad t_1=0 .
\]
To remove the fictitious collisions, bound one of two same-index
densities by $C/b_h$, use $w_i^2\le w_i$, and sum over the remaining
indices without restrictions. For each possible collision the error
is bounded by $C\delta/b_h$ times an integral of $k-1$ translated
profiles, which is bounded almost surely by local $L^{k-1}$
convergence and H\"older on a buffered compact interval. The main
integral tends to $(\prod_{j=2}^k|B_j|)\int_J\rho_\chi^k$, by the
lemma, H\"older, and continuity of translations in local $L^k$,
uniformly for the bounded $t_j$.

In the conditional variance, disjoint tuples have zero covariance.
Two intersecting tuples with $v$ distinct vertices, $k\le v\le2k-1$,
form two connected stars sharing a vertex. Every energy in their
union is within $C\delta$ of the first anchor, whatever the common
indices. Bound their covariance above by their joint occurrence
probability. Use each weight only once, discard distinctness in the
resulting sum of \emph{density products}, and allow all $v-1$ offsets
from that anchor in $[-C,C]$. The resulting upper bound for each
incidence pattern is
\[
 C\delta\int_{J\times[-C,C]^{v-1}}
     \prod_{j=1}^v\mu_h(x+\delta t_j)\,dx\,dt_2\cdots dt_v .
\]
Here the power is $\delta^2\delta^{v-1}\delta^{-v}=\delta$, from
two count normalizations, $v-1$ offset integrations and the $v$
density sums. By H\"older in probability and the uniform $v$th moment
bound in the lemma, the expected integral is bounded independently
of $h$. There are only finitely many patterns for fixed $k$, so
$\EE\operatorname{Var}(S_h\mid Y_h)=O(\delta)$. Summability yields
almost-sure convergence of $S_h$ to the same limit as its conditional
mean. Take a countable intersection over orders and rational tests;
positivity and absolute continuity of the limiting integrals give
simultaneous limits for real endpoints.

On the regular band all actual levels have weight one and
$\rho_\chi=\rho_H$ almost everywhere. Partition an interior energy
interval into small cells. On a cell $I$ select
$\lambda\in\rho_H(I)$: bounded unfolded offsets are bounded raw
offsets times $\delta$, by the positive minimum of $\rho_H$.
Each unfolded offset differs from $\lambda$ times the raw scaled
offset by $O(\operatorname{osc}_I\rho_H+\delta)$, uniformly for
fixed bounded windows. Squeeze with the enlarged and shrunken raw
intervals divided by $\lambda$. On outer strips of fixed width
$u$ at the band endpoints the raw upper bound with all offsets
in a fixed interval is $O(\int_{\rm strips}\rho_\chi^k)$ and tends
to zero with $u$. Sending first $N$, then inverse mesh and $1/u$
to infinity, and dividing by $\Theta_H$, gives
$(\prod |B_j|)\Theta_H^{-1}\int_{a_0}^{b_0}\rho_H^k/\rho_H^{k-1}
=\prod |B_j|$. The actual unfolded conclusion is measurable from the
original field, so holds after restriction to $\mathcal G$. No
conditional Gaussian independence under that final law was assumed.
\end{proof}

\begin{corollary}\label{cor:window-cov}
At a uniform unfolded origin $U_N$, the counts in any finite
collection of fixed bounded intervals converge jointly in all mixed
moments to the corresponding counts of a unit Poisson process.
In particular, for any two such intervals $I,J$,
\[
 \operatorname{Cov}_{U_N}(\eta_N(I),\eta_N(J))\longrightarrow |I\cap J|.
\]
No interval or moment order is allowed to grow with $N$.
\end{corollary}
\begin{proof}
Take bounded intervals $I_1,\ldots,I_k$. Consider the number $Z_N$
of ordered distinct indices whose displacements from $U_N$ fall
in these respective intervals. For $k=1$ its mean tends to $|I_1|$
by the first-count squeeze in Theorem~\ref{thm:local}.
For $k\ge2$ the set of admissible origins for fixed distinct levels
has length at most
\[
 K(t_2,\ldots,t_k)=|I_1\cap(I_2-t_2)\cap\cdots\cap(I_k-t_k)|,
 \qquad t_j=x_{i_j}-x_{i_1}.
\]
This continuous compactly supported kernel has integral
$\prod|I_j|$ by Fubini. The box limits in Theorem~\ref{thm:pairs}
give convergence against $K$ by uniform step approximation on a
bounding box; its factorial mass is bounded. Thus
$\limsup\EE_{U_N}Z_N\le\prod|I_j|$.
Conversely, the weak local limit gives convergence in law of $Z_N$
to the corresponding Poisson distinct-index count: endpoints almost
surely carry no point, and the distinct-index count is a polynomial
in counts on the finitely many partition cells cut out by the
endpoints. Its limiting mean is $\prod|I_j|$ by the Poisson
factorial moment formula. Truncating the nonnegative $Z_N$ before
taking expectations gives the reverse liminf. Finally expand an
ordinary product of interval counts over partitions of its positions
by equal point indices. Each part replaces its intervals by their
intersection and the remaining indices are distinct. The finite
expansion gives the Poisson mixed moments, including the stated
covariance on restoring the diagonal.
\end{proof}

\begin{remark}\label{rem:pair-stability}
The $o(\delta)$ matched perturbations in Section~\ref{sec:process}
also preserve Theorem~\ref{thm:pairs} at every fixed order and
Corollary~\ref{cor:window-cov}, counting distinct indices.
For levels retained in both arrays the unfolded offsets change
by $o(1)$ uniformly, permitting a squeeze between fixed enlargements
and shrinkages of the offset intervals. Merely deleting $o(M_N)$
levels would not justify this comparison. Here a point whose band
membership changes has original energy within $o(\delta)$ of an endpoint.
Every other member of a tuple counted in either array has original
energy within $C\delta$ of that point, by the positive minimum of
the unfolding density and the matching bound. In a fixed slightly
enlarged regular band these levels all have cutoff weight one.
Re-anchor such a tuple at a crossing point, allowing at most $k$
choices for its position and enlarging all offsets to $[-C,C]$.
The raw tuple upper bound of the theorem on strips of width $u$
around the endpoints gives a limsup of at most
$C'\int_{\rm strips}\rho_\chi^k$, which vanishes with $u$.
Finally shrink the offset enlargements to zero. The count moments
then follow from the preserved weak law and factorial correlations,
as in the corollary.
\end{remark}

\section*{Use of AI}
This manuscript is primarily AI-generated, arising from mathematical
research investigations directed by the author. OpenAI's GPT-6 Pro was
used in earlier manuscript preparation, and GPT-6.2 Astra was used in
further literature review and revision.
\bibliographystyle{amsplain}
\bibliography{references}
\end{document}